\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}

\title{A short proof of the Jordan sparsity theorem}
\author{Xingzhi Zhan\thanks{E-mail address: \texttt{zhan@math.ecnu.edu.cn}}\\[6pt]
\small Department of Mathematics, East China Normal University, Shanghai 200241, China}
\date{29 December 2026}

\begin{document}
\maketitle
\begin{abstract}
We give a short new proof of the Jordan sparsity theorem.
In each similarity class of square complex matrices, the Jordan
canonical form has the largest number of off-diagonal zero entries.
The matrices attaining this maximum are precisely those that are
monomially similar to the Jordan canonical form.
\end{abstract}


\vskip 3mm

\vskip 8mm

For a square matrix $A$, denote by $\zeta(A)$ the number of
off-diagonal zero entries of $A$. A matrix is \emph{monomial} if it has
exactly one nonzero entry in each row and each column.
Two square matrices $A$ and $B$ are \emph{monomially similar}
if $B=M^{-1}AM$ for some monomial matrix $M$.

In 2008, Brualdi, Pei and Zhan \cite{BPZ} proved the following result.

\medskip
\noindent
{\bf Theorem 1} (Jordan sparsity theorem).
{\it Let $A$ be a square complex matrix and let $J(A)$ be a
Jordan canonical form of $A$. If a matrix $B$ is similar to $A$, then
$$
\zeta(B)\leq \zeta(J(A)).
$$
Equality holds if and only if $M^{-1}BM=J(A)$ for some monomial
matrix $M$.}

Theorem 1 gives a combinatorial characterization of the Jordan
canonical form. Up to monomial similarity, it is the unique matrix in
its similarity class with the largest number of off-diagonal zero entries.

The original proof uses [1, Lemma 1] to establish the inequality in full generality. To
determine when equality holds, it first treats the single-block case by induction on the
order of the matrix and then reduces the general case to the single-block case. Both steps
use the same lemma, a matrix-theoretic result proved using elementary graph theory.

Theorem 1 appears in two books \cite{HJ} and \cite{Z}. In this note we give a
short new proof suitable for an undergraduate textbook on linear algebra.

\medskip
\noindent
{\bf Proof of Theorem 1.}
Let $n$ be the order of $A$, and let $k$ be the number of Jordan blocks of $J(A)$. Then $J(A)$ has
exactly $n-k$ off-diagonal nonzero entries. Hence $\zeta(J(A))=n(n-1)-(n-k)=n(n-2)+k$.

For $1\leq j\leq n$, let $e_j$ denote the $j$th standard basis vector
of $\mathbb C^n$.
Let $s$ be the number of columns of $B=(b_{ij})$ whose off-diagonal entries
are all zero. For each such column $j$, we have $Be_j=b_{jj}e_j$.
Thus the corresponding $s$ standard basis vectors are linearly
independent eigenvectors of $B$. For each eigenvalue $\lambda$ of $B$,
let $s_\lambda$ be the number of these $s$ vectors with eigenvalue
$\lambda$. Their linear independence gives
$s_\lambda\leq\dim\ker(B-\lambda I)$. Since $B$ is similar to $A$,
this dimension equals the number of Jordan blocks of $J(A)$ associated
with $\lambda$. Summing over the distinct eigenvalues of $B$, we obtain
$$
s=\sum_\lambda s_\lambda\leq\sum_\lambda\dim\ker(B-\lambda I)=k.
$$

Each of these $s$ columns contains $n-1$ off-diagonal zeros, and
each remaining column contains at most $n-2$. Hence
$$
\zeta(B)\leq s(n-1)+(n-s)(n-2)=n(n-2)+s
\leq n(n-2)+k=\zeta(J(A)).
$$

Suppose that $\zeta(B)=\zeta(J(A))$. Then $s=k$ and each of the other
$n-k$ columns contains exactly one off-diagonal nonzero entry. For every
$\lambda$, the matrices $B-\lambda I$ and $B^T-\lambda I$ have the same
rank and hence the same nullity. Thus the Jordan form of $B^T$ also has
$k$ blocks. Since $\zeta(B^T)=\zeta(B)$, the column argument applied to
$B^T$ shows that each row of $B$ contains at most one off-diagonal
nonzero entry.

Form the digraph $D$ on the vertex set $\{1,\ldots,n\}$ with an arc
$i\to j$ if and only if $i\ne j$ and $b_{ij}\ne 0$. Each vertex has
indegree and outdegree at most one. The vertices of each component of
the underlying undirected graph induce in $D$ either a directed path,
possibly a single vertex, or a directed cycle, possibly of length two.
Each such path has exactly one vertex of indegree zero, and each such
cycle has none. The vertices of indegree zero correspond precisely to
the $k$ columns with all off-diagonal entries zero. Hence exactly $k$
components induce directed paths.

A simultaneous permutation of rows and columns makes $B$ block
diagonal, with one block for each component. The direct sum of the
Jordan forms of these blocks is a Jordan form of $B$. Each diagonal
block contributes at least one Jordan block. The $k$ paths therefore
account for all $k$ Jordan blocks. Thus there are no cycles, and each
path contributes exactly one Jordan block.

Ordering the vertices along a directed path of order $m$ gives an upper
bidiagonal block $C$. Since $C$ is similar to a single Jordan block,
it has only one distinct eigenvalue, say $\lambda$. As $C$ is upper
triangular, all its diagonal entries are equal to $\lambda$.
The superdiagonal entries $c_1,\ldots,c_{m-1}$ are nonzero because
they correspond to the arcs of the path. Let
$S=\operatorname{diag}(d_1,\ldots,d_m)$, where $d_1=1$ and
$d_{i+1}=d_i/c_i$ for $1\leq i<m$. Then $c_i d_{i+1}/d_i=1$ for
$1\leq i<m$, so $S^{-1}CS=J_m(\lambda)$.
Combining the diagonal scalings and permuting the blocks into the
order prescribed by $J(A)$ gives the required monomial similarity.

Conversely, if $M^{-1}BM=J(A)$ for some monomial matrix $M$,
then $\zeta(B)=\zeta(J(A))$, since monomial similarity merely
permutes and rescales the off-diagonal entries.\hfill$\Box$

\section*{\normalsize Declaration of AI Use}

ChatGPT was used to assist in developing the proof.


\begin{thebibliography}{9}

\bibitem{BPZ}
R.A. Brualdi, P. Pei and X. Zhan, An extremal sparsity property of the Jordan canonical form,
Linear Algebra Appl., 429(2008), 2367--2372.

\bibitem{HJ}
R.A. Horn and C.R. Johnson, Matrix Analysis, Second edition,
Cambridge University Press, 2013.

\bibitem{Z}
Y.H. Zhang, A Course in Matrix Theory (in Chinese), Peking University Press, 2026.
\end{thebibliography}
\end{document}